\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amssymb}
\usepackage[sc]{mathpazo}
\usepackage{microtype}
\usepackage[a4paper,textwidth=148mm,textheight=226mm,centering,
            headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{xcolor}
\definecolor{inklink}{RGB}{20,78,93}
\usepackage[colorlinks=true,allcolors=inklink,pdfencoding=auto,psdextra]{hyperref}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newcommand*{\papername}{The exact principal submatrix threshold for factor analysis}
\newcommand*{\paperby}{Kevin Cui}
\hypersetup{pdftitle={\papername},pdfauthor={\paperby},
  pdfsubject={Mathematical statistics, algebraic statistics, and matrix completion},
  pdfkeywords={factor analysis, principal submatrices, positive semidefinite completion, complex algebraic closure}}
\DeclareTextFontCommand{\code}{\fontencoding{OT1}\ttfamily}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\spanof}{span}
\DeclareMathOperator{\rad}{rad}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\one}{\mathbf 1}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\thresh}{\left\lfloor (m+3)^2/4\right\rfloor}
\newcommand{\stp}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\newcommand{\displaytitle}{{\LARGE\bfseries The exact principal submatrix\\[2pt]threshold for factor analysis}}
\title[The principal submatrix threshold for factor analysis]{\displaytitle}
\author{\paperby}
\date{28 December 2026}

\begin{document}
\begin{abstract}
For the real factor analysis model with at most $m$ factors and strictly
positive diagonal noise, we prove that the least order of principal
submatrices that determines membership is $\thresh$.  By contrast, for
the complex algebraic closure of the model, we prove that the exact
principal submatrix threshold is $2m+2$, settling the set-theoretic and
radical-ideal part of Question~29 of Drton, Sturmfels and Sullivant.
Thus the real and complex thresholds separate starting at $m=3$: a
nine-variable covariance matrix can fail the three-factor model although
all its eight-variable restrictions admit three-factor representations.
The real upper bound uses a largest nonsingular submatrix with disjoint
row and column indices, controlling both the dimension of a family of
paired vectors and the number of exceptional diagonal entries.  We
construct sharp real examples by repeating the labels of an indefinite
matrix, give a complete necessary and sufficient classification of
maximal minimal obstructions for every $m\geq 3$, and prove that the
same threshold $\thresh$ is sharp in Lorentz signature.
\end{abstract}
\maketitle

\section{The test size}\label{sec:first}

Suppose every principal submatrix of order $t$ of a covariance matrix
admits a representation with at most $m$ factors.  The loading matrices
chosen on different subsets need not agree where the subsets overlap.
How large must $t$ be to ensure a single representation on all variables?

For integers $p\geq 1$ and $m\geq 0$, write
\[
 \F_{p,m}=\{D+LL\T:\ D\text{ is positive definite and diagonal},
                     \ L\in\R^{p\times m}\}.
\]
We allow the loading matrix to have rank less than $m$.
For an index set $S$ let $\Sigma[S]$ denote the principal submatrix on
$S$, with the observed diagonal retained.

\begin{theorem}\label{th:main}
Let $T(m)=\thresh$.  For every real positive definite matrix $\Sigma$
of order $p\geq T(m)$,
\[
 \Sigma\in\F_{p,m}
 \quad\Longleftrightarrow\quad
 \Sigma[S]\in\F_{T(m),m}\quad\text{for every } S \text{ with } |S|=T(m).
\]
No smaller positive integer has this property for all $p$ at least that
integer.
\end{theorem}

The algebraic closure behaves differently.  Write $V_{p,m}$ for the
Zariski closure over $\C$ of the off-diagonal projections of complex
symmetric $p\times p$ matrices of rank at most $m$ (with ordinary
transpose throughout, viewing the observed diagonal as a free parameter).
This is the symmetric projection in \cite[Theorem 1.2]{Dr}.

\begin{theorem}\label{th:complex}
For every $m\geq 0$ and every complex symmetric off-diagonal array $B$
of order $p\geq 2m+2$,
\[
 B\in V_{p,m}
 \quad\Longleftrightarrow\quad
 B[S]\in V_{2m+2,m}\quad\text{for every } S \text{ with } |S|=2m+2.
\]
No smaller positive integer has this property for all $p$ at least that
integer.
\end{theorem}

\begin{center}
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{6.5pt}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\hline
$m$ & 0&1&2&3&4&5&6&7&8\\
\hline
Real model $T(m)$ & 2&4&6&9&12&16&20&25&30\\
Complex closure $2m+2$ & 2&4&6&8&10&12&14&16&18\\
\hline
\end{tabular}
\end{center}

Drton and Xiao \cite[Theorem 1]{DX} proved Theorem~\ref{th:main} for
$m\leq 2$.  Their discussion in \cite[\S4]{DX} considers both the real
model and its closure, suggests the order $2(m+1)$ in general, and gives
an example showing that a smaller order cannot suffice.  Theorems~\ref{th:main}
and~\ref{th:complex} resolve the distinction completely: the proposed
order $2m+2$ is exact for the complex algebraic closure, whereas the
real model with positive diagonal noise requires an excess of
$\lfloor(m-1)^2/4\rfloor$ variables starting at $m=3$.

By Hilbert's Nullstellensatz, Theorem~\ref{th:complex} gives the radical
ideal identity
\[
 I_{p,m}=\rad\Bigl(\sum_{|S|=2m+2} I_{S,m}\Bigr)\qquad (p\geq 2m+2),
\]
where $I_{p,m}$ is the vanishing ideal of $V_{p,m}$ and each $I_{S,m}$
is extended to the ambient coordinate ring.  This settles the
set-theoretic and radical-ideal part of \cite[Question 29]{DSS} and
gives an exact quantitative bound for the finiteness theorem of Draisma
\cite[Theorem 1.2]{Dr}.  It does not address ideal generation without
taking the radical.

For the real model, membership in $\F_{p,m}$ is equivalent to seeking a
positive semidefinite matrix $M$ of rank at most $m$ with the
off-diagonal entries of $\Sigma$ and diagonal satisfying
\begin{equation}\label{eq:noise}
             0\leq M_{ii}<\Sigma_{ii}\qquad(1\leq i\leq p).
\end{equation}
A Gram factorization of $M$ gives the loading matrix, and
$\Sigma_{ii}-M_{ii}$ is the noise variance at $i$.

A nonzero disjoint minor of order $m$ can force a missing diagonal
entry in a rank-$m$ completion \cite[Lemma 1]{DX}.  We use a maximal
disjoint minor even when its order $s$ is smaller than $m$.  It predicts
all diagonal entries outside its two index sets, with at most $m-s$
exceptions per completion.  Symmetry places the prediction data in a
space of dimension at most $s$.  For $1\leq s\leq m$, a counting
argument then bounds the size of a minimal obstruction by $s(m-s+3)$.
At the maximum obstruction size $T(m)$, this count forces complete
structural rigidity for every $m\geq 3$ together with an exact criterion
for the observed diagonal (Theorem~\ref{th:rigid}).  Over $\C$, by
contrast, allowing diverging diagonal limits reduces membership in
$V_{p,m}$ to hitting a family of two-dimensional row subspaces, where a
subspace-lattice bound yields $2m+2$ directly (Section~\ref{sec:complex}).

\section{Nine variables and three factors}\label{sec:nine}

Partition nine indices into three groups of size three.  Give $\Sigma$
diagonal entries $29$, off-diagonal entries $5$ within a group and
entries $-3$ between groups.  It is positive definite by strict diagonal
dominance, since $2\cdot5+6\cdot3=28$.

After a deletion two groups remain intact.  Use the indicated row of $L$
for every member of each intact group and the last two rows for the two
remaining members of the damaged group.
\begin{center}
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}lrrrc@{}}
\hline
Variables & $L_1$ & $L_2$ & $L_3$ & Noise variance\\
\hline
First intact group & $1$ & $2$ & $0$ & $24$\\
Second intact group & $1$ & $-2$ & $0$ & $24$\\
First survivor & $-3$ & $0$ & $2$ & $16$\\
Second survivor & $-3$ & $0$ & $-2$ & $16$\\
\hline
\end{tabular}
\end{center}
The inner products between the last two rows and between the first two
rows are $5$ and $-3$, respectively.  Each survivor pairs to $-3$ with
either intact group.  Thus every eight-variable restriction belongs to
$\F_{8,3}$.

Now suppose that a representation exists on all nine indices.  Choose
three disjoint transversals $A,B,C$, each ordered by group.  The inner
products between the loading rows on $A$ and $B$ form the matrix below,
where $J_r$ denotes the $r\times r$ matrix of ones.
\[
        H=8I_3-3J_3,\qquad
        \operatorname{spec}(H)=\{8,8,-1\}.
\]
Since $H$ is invertible, the three rows on $B$ span $\R^3$.
Each row on $C$ has the same inner products against this basis as the
corresponding row on $A$, so those two rows coincide.  The block on
$A,C$ now identifies $H$ with the Gram matrix on $A$, contrary to its
negative eigenvalue.

Note that repeating $H$ in full, including its diagonal $5$, gives an
exact complex (and indefinite real) symmetric completion of rank three,
so this array belongs to $V_{9,3}$.  It separates exact real membership
from the complex closure at $m=3$.

\section{A bound for diagonal completion}\label{sec:bound}

Fix symmetric real off-diagonal entries $b_{ij}$ on a finite index set
and, for each $i$, an arbitrary set $D_i\subseteq\R$ of allowed diagonal
values.  Fix nonnegative integers $m,m_+,m_-$.  A completion is feasible
if its rank is at most $m$ and it has at most $m_+$ positive and at most
$m_-$ negative eigenvalues, counted with multiplicity.  Call an
infeasible instance \emph{minimal} if every proper principal restriction
is feasible.  A disjoint minor is a minor with disjoint row and column
sets.  Its entries are all specified.

\begin{theorem}\label{th:completion}
Every infeasible instance has an infeasible principal restriction of
order at most $T(m)$.  More precisely, let $n$ be the order of a minimal
infeasible instance and let $s$ be the largest order of a nonzero
disjoint minor, with $s=0$ if all off-diagonal entries vanish.  Then
\begin{equation}\label{eq:three}
   n\leq
   \begin{cases}
        m+1 & s=0,\\
        s(m-s+3) & 1\leq s\leq m,\\
        2m+2 & s>m.
   \end{cases}
\end{equation}
\end{theorem}

\begin{proof}
For $s=0$, an empty $D_i$ is a one-index obstruction.  Otherwise choose
zero wherever allowed.  Of the other positions, some require a positive
value, some require a negative value, and the rest permit either sign.
The total number of these positions must be at most both $m$ and
$m_++m_-$.  The two forced counts must be at most $m_+$ and $m_-$,
respectively.  These conditions suffice by assigning the flexible signs
to the remaining capacities.  Any failure has a witness on at most
$m+1$ indices.  For $s>m$, a nonzero disjoint minor of order $m+1$
uses only $2m+2$ indices and prevents any completion of rank at most $m$.

\stp{Paired vectors}
Let $1\leq s\leq m$ and choose disjoint lists $A,B$ of length $s$ for
which $C=b[A,B]$ is invertible.  Let $U$ consist of the other indices,
and set $d=m-s$.  For $i\in U$ put
\begin{equation}\label{eq:pair}
       u_i=b[i,B]C^{-1},\qquad v_i=b[A,i],\qquad z_i=u_i v_i.
\end{equation}
Thus $u_i$ is a row and $v_i$ is a column.  For distinct $i,j\in U$
the minor on rows $A,i$ and columns $B,j$ is disjoint of order $s+1$.
It vanishes, so its Schur complement gives
\begin{equation}\label{eq:cross}
               b_{ij}=u_i v_j=u_j v_i .
\end{equation}
Consequently the span $W$ of the vectors $w_i=(u_i,v_i)$ has dimension
at most $s$.  Indeed the alternating form
\[
        \big((u,v),(u',v')\big)\longmapsto uv'-u'v
\]
is nondegenerate in dimension $2s$.  Equation~\eqref{eq:cross} makes
$W$ a subspace of its orthogonal complement for this form.

\stp{Exceptional diagonal positions}
Let $V\subseteq U$ and let $M$ be a feasible completion on
$A\cup B\cup V$.  In the submatrix with rows $A,V$ and columns $B,V$
the Schur complement of $C$ is diagonal by \eqref{eq:cross}.  Thus
\begin{equation}\label{eq:exception}
 s+\#\{j\in V:M_{jj}\ne z_j\}
     =\rank M[A\cup V,B\cup V]\leq m .
\end{equation}
Set $B_0=\{i\in U:z_i\notin D_i\}$ and $b=|B_0|$.  If $b>d$, the two
lists and $d+1$ such positions already witness failure, so
$n\leq 2s+d+1\leq s(d+3)$.  Henceforth $b\leq d$ and $R=U\setminus B_0$.

\stp{Extending a deletion}
For each $i\in R$ choose a feasible completion omitting $i$.  The
choice may depend on $i$.  In this completion put
\[
 N_i=\{j\in R\setminus\{i\}:M_{jj}=z_j\}.
\]
At most $d-b$ members of $R\setminus\{i\}$ are missing from $N_i$, by
\eqref{eq:exception}.  We claim that
\begin{equation}\label{eq:outside}
                  w_i\notin\spanof\{w_j:j\in N_i\}.
\end{equation}
Otherwise take $w_i=\sum_{j\in N_i} c_j w_j$.  Append the same linear
combination of the rows of $M$ and the transposed combination of its
columns.  The entries against $A,B$ agree by \eqref{eq:pair}.  Against
any $\ell\in U\setminus\{i\}$ the new entry is
$\sum_j c_j u_jv_\ell=u_iv_\ell$.  This calculation includes $j=\ell$
because every row used belongs to $N_i$.  The new diagonal entry is
\[
              \sum_{j,k\in N_i} c_j c_k u_j v_k
                =u_i v_i=z_i\in D_i .
\]
Subtracting the added combination back in both directions gives a
congruence with $M\oplus 0$.  This preserves the rank and the two
inertia bounds, contradicting infeasibility.

\stp{Counting the indices}
By \eqref{eq:outside} choose for each $i\in R$ a linear functional
$\ell_i$ on $W$ that is one on $w_i$ and zero on the vectors indexed by
$N_i$.  In the matrix $(\ell_i(w_j))_{i,j\in R}$ each row has at most
$d-b+1$ nonzero entries and every diagonal entry is one.  Its rank
is at most $\dim W\leq s$.  Choose a basis from its rows.  The supports
of those rows cover $R$, since a column missed by all of them would
vanish identically.  We obtain
\begin{equation}\label{eq:count}
 |R|\leq s(d-b+1),\qquad
 n=2s+b+|R|\leq s(d+3)-(s-1)b.
\end{equation}
This proves \eqref{eq:three}.  Maximizing $s(m+3-s)$ over integers
gives $\thresh$, which also dominates $m+1$ and $2m+2$.  Any finite
infeasible instance contains a minimal one.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{th:main}]
Use $m_+=m$, $m_-=0$ and $D_i=[0,\Sigma_{ii})$ in
Theorem~\ref{th:completion}.  An infeasible restriction of order at most
$T(m)$ can be enlarged to one of order exactly $T(m)$ when $p\geq T(m)$.
It remains infeasible because a representation restricts to every
principal submatrix.  This also proves the forward implication.
\end{proof}

\section{A sharp family for every number of factors}\label{sec:sharp}

\begin{proof}[Sharpness in Theorem~\ref{th:main}]
For $m=0$ take a positive definite matrix of order two with nonzero
off-diagonal entry.  For $m=1$ take two disjoint pairs with diagonal
two, within-pair entries one and between-pair entries zero, as in
\cite[\S4, Example 1]{DX}.  The block between two disjoint transversals
has rank two.  After a deletion give the intact pair a common loading
of one and the remaining row loading zero.

For $m\geq 2$ let
\[
     s=\lfloor(m+3)/2\rfloor,\quad k=m+3-s,\quad n=sk=T(m).
\]
Then $2\leq s\leq m$ and $k\geq 3$.  Let $\one$ denote the column of
ones and take
\begin{equation}\label{eq:H}
                        H=(2s-1)I_s-2J_s .
\end{equation}
Its eigenvalue on the all-ones vector is $-1$ and the other eigenvalues
are $2s-1$.  Deleting any one label $a$ gives a positive definite matrix
$H[-a]$ with eigenvalue one on the all-ones vector.

Make $k$ copies of each of the $s$ labels.  For distinct positions
labelled $a,b$ specify the entry $H_{ab}$, including $H_{aa}$ for two
different copies of the same label.

\stp{Failure on the full set}
Choose two disjoint transversals for $A,B$.  Their mixed block is $H$.
For each remaining copy of label $a$, formula \eqref{eq:pair} gives
$z_i=H_{aa}$.  The identities \eqref{eq:cross} follow directly from
the repeated labels.  By \eqref{eq:exception} at most $m-s=k-3$
predictions can fail.  Each label has $k-2$ remaining copies, so at
least one copy of each label has its predicted diagonal.  These copies
give the indefinite principal submatrix $H$ in a purported positive
semidefinite completion.  This obstruction is independent of the
observed diagonal.

\stp{Feasibility after every deletion}
Suppose a copy of $a$ is lost.  Use Gram vectors for $H[-a]$ in
$\R^{s-1}$, repeating each vector on the corresponding intact group.
In their span let $p$ be the unique vector pairing to $-2$ with every
one of the $s-1$ vectors.  Then
\[
 q=\|p\|^2=4\,\one\T H[-a]^{-1}\one=4(s-1),\qquad
 \delta=q-H_{aa}=2s-1 .
\]
On the $k-1$ surviving copies of $a$ take $p+v_j$, with the $v_j$ in
an orthogonal subspace and with Gram matrix
\begin{equation}\label{eq:simplex}
                 \delta\big((k-1)I_{k-1}-J_{k-1}\big).
\end{equation}
This matrix is positive semidefinite of rank $k-2$.  Its off-diagonal
entries are $-\delta$, exactly the correction needed to obtain
$H_{aa}$.  The total dimension is $(s-1)+(k-2)=m$.

Choose a common observed diagonal strictly larger than both
\[
       (k-1)(2s-3)+2k(s-1)
       \quad\text{and}\quad
       4(s-1)+(k-2)(2s-1).
\]
The first number is the absolute off-diagonal row sum, and the second
is the largest squared loading norm after a deletion.  Strict diagonal
dominance gives a positive definite covariance matrix.  Every proper
restriction admits a representation with strictly positive noise.
\end{proof}

The argument also gives the same threshold if zero noise variances are
allowed, since the upper bound permits closed intervals and the lower
bound excludes any global positive semidefinite completion of rank at
most $m$.  When $m=3$, taking one more than the larger bound above gives
diagonal $19$, with entries $3$ within groups and $-2$ between groups.
Section~\ref{sec:nine} uses a different matrix to obtain integer loadings.

\section{Complete structure at equality}\label{sec:rigid}

When $m\geq 3$, equality at the largest minimal obstruction size $T(m)$
determines both the off-diagonal pattern (up to permutation and nonzero
diagonal rescaling) and an exact criterion for the observed diagonal.

\begin{theorem}\label{th:rigid}
Let $m\geq 3$.
\begin{enumerate}
\item[\rm (a)] Suppose a positive definite covariance matrix $\Sigma$ of
order $T(m)$ is outside $\F_{T(m),m}$ and every one-variable deletion
belongs to $\F_{T(m)-1,m}$.  After permuting indices and rescaling
individual variables by nonzero real numbers, its off-diagonal array is
obtained by repeating $s$ labels, each $k=m+3-s$ times, where
$s,k\geq 3$ and $sk=T(m)$.  There is a symmetric $s\times s$ matrix $H$
with one negative and $s-1$ positive eigenvalues, and every principal
deletion $H[-a]$ positive definite, such that the entry between any two
distinct positions with labels $a,b$ is $H_{ab}$.
\item[\rm (b)] Conversely, suppose a positive definite covariance matrix
$\Sigma$ has such a repeated-label off-diagonal array with label matrix
$H$ of inertia $(s-1,1)$ and every $H[-a]$ positive definite.  Write
$I_a$ for the $k$ positions of label $a$, and set
\[
 d_j=\Sigma_{jj}-H_{aa}\quad(j\in I_a),\qquad
 \delta_a=-1/(H^{-1})_{aa}>0 .
\]
Then $\Sigma$ is a minimal nonmember of $\F_{T(m),m}$ if and only if
$d_j>0$ for all $j$ and
\begin{equation}\label{eq:slack}
       \sum_{j\in I_a\setminus\{i\}}\frac{\delta_a}{d_j}<1
                        \qquad(a=1,\ldots,s,\ i\in I_a).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Fix a positive definite minimal nonmember $\Sigma$ of order $T(m)$ with
off-diagonal data $b$, and choose a maximal disjoint block $C=b[A,B]$ of
order $s$ as in Section~\ref{sec:bound}.  Since $T(m)>2m+2$ for
$m\geq 3$, we have $1\leq s\leq m$.  Equality in \eqref{eq:count} forces
$s$ to maximize $s(m+3-s)$, so $s\geq 3$ and $k=m+3-s\geq 3$.  If $b>d$
we would obtain the strictly smaller bound $2s+d+1<s(d+3)$.  Hence
$b=0$, $|U|=s(d+1)$ and $0\leq z_i<\Sigma_{ii}$ for every $i\in U$.
This holds for every maximizing choice of $A,B$.

We treat the two regimes $d=m-s\geq 1$ and $d=0$ separately to recover
the repeated-label classes.

\stp{The case $d\geq 1$}
The row basis in the support count has size $s$.  Its supports must be
disjoint sets of size $d+1$ covering $U$.  The corresponding functionals
form a basis of $W^*$, since the evaluation rows are independent and
$\dim W\leq s$.  In these coordinates each $w_i$ has just one nonzero
entry.  Thus the exterior vectors lie on $s$ independent lines, with
$d+1$ indices on each.

Say that $i$ and $j$ are equivalent if $i=j$ or there is a nonzero
scalar $c$ such that $b_{i\ell}=c b_{j\ell}$ for all
$\ell\notin\{i,j\}$.  This relation is transitive.  Indeed if $i,j,k$
are distinct with successive multipliers $c,e$, the relation with
multiplier $ce$ holds away from all three positions.  The omitted middle
position satisfies $b_{ij}=e b_{ik}=ec b_{jk}=ce b_{kj}$ by symmetry.
For exterior indices, \eqref{eq:pair} and \eqref{eq:cross} identify the
equivalence classes precisely with the lines just obtained.

For every exterior index $i$, both $u_i$ and $v_i$ are nonzero.  If
either were zero, all $d+1$ members of its class in $U$ would have
predicted diagonal zero while having a nonzero entry against one of the
two lists.  Delete an exterior member of another class.  By
\eqref{eq:exception} at least one of those $d+1$ predictions holds in
the resulting completion.  A zero diagonal entry in a positive
semidefinite matrix forces the entire row to vanish, a contradiction.

If $(u_i)_a\ne 0$ for $a\in A$, replacing $a$ by $i$ in $A$ gives
another invertible disjoint block, by row expansion in \eqref{eq:pair}.
In the new exterior the class of $i$ still has $d\geq 1$ members, and
each other old class retains $d+1$.  The same equality argument for the
new block forces $a$ into the class of $i$.  Each class therefore
contains at least one index from $A$, hence exactly one.  The column
argument gives exactly one from $B$ as well, yielding $s$ equivalence
classes of size $d+3=k$.

\stp{The boundary case $d=0$}
This case occurs only when $m\in\{3,4\}$, with $|U|=s=m\geq 3$ and
$k=3$.  For each $k'\in U$, fix a feasible Gram completion $M^{(k')}$ on
the deletion of $k'$.  Its rank is exactly $s$ because of $C$, so the
loading rows on $A$ and on $B$ are each a basis of $\R^s$.  Put
$Q^{(k')}=M^{(k')}[A,A]$.  For every $j\in U\setminus\{k'\}$ the loading
row of $j$ is the combination $u_j$ of the rows on $A$, as seen by
pairing with the rows on $B$.  Pairing with $A$ gives
\begin{equation}\label{eq:force}
                      Q^{(k')}u_j\T=v_j .
\end{equation}
Only the diagonal entries of the different $Q^{(k')}$ can vary.

Fix $i\in U$.  Suppose every $a\in A$ with $(u_i)_a\ne 0$ also occurs in
the support of some $u_j$, $j\in U\setminus\{i\}$.  We claim that
$Q^{(i)}u_i\T=v_i$.  In a row $a$ with $(u_i)_a=0$ this follows from
\eqref{eq:force} using any deletion $k'\ne i$, since the diagonal entry
at $a$ is multiplied by zero.  Otherwise choose $j\in U\setminus\{i\}$
with $(u_j)_a\ne 0$ and then $k'\in U\setminus\{i,j\}$, possible since
$|U|=s\geq 3$.  Row $a$ of \eqref{eq:force} for $j$, in deletions $i$
and $k'$, gives $Q^{(i)}_{aa}=Q^{(k')}_{aa}$.  Applying \eqref{eq:force}
for $i$ in deletion $k'$ proves the claim row by row.

Appending to $M^{(i)}$ the loading row with coefficients $u_i$ on $A$
then matches all entries against $A,B$ and against every
$j\in U\setminus\{i\}$ (by \eqref{eq:cross}), with allowed squared norm
$u_i v_i=z_i\in[0,\Sigma_{ii})$, contradicting minimality.  Thus every
$i\in U$ has a coordinate in the support of $u_i$ belonging to no other
such support.  Since $|U|=|A|=s$, these $s$ private coordinates are
distinct and exhaust $A$, so each $u_i$ has exactly one nonzero
coordinate.  The corresponding row of $A$ is proportional to row $i$
away from those two positions: against $B$ by \eqref{eq:pair}, against
$A$ by \eqref{eq:force} in a deletion other than $i$, and against $U$ by
\eqref{eq:cross}.  Interchanging $A$ and $B$ matches $U$ bijectively to
$B$ as well, giving $s$ equivalence classes of size $3=k$.

\stp{Common label matrix and inertia}
In both cases, within each class choose a reference index and rescale
each other index by the reciprocal of the multiplier comparing its row
to the reference away from the two positions.  After these rescalings
the entries between any two distinct classes are constant by symmetry.
The entries within a class are also constant: for two nonreference
indices $i,j$ and reference $a$ the rescaled entries satisfy
$b'_{ij}=b'_{aj}=b'_{ia}$.  Thus a single symmetric $s\times s$ label
matrix $H$ specifies all off-diagonal entries.  The rescaled and
reordered mixed block $C$ equals $H$, so $H$ is invertible.  Every
position can be placed outside two disjoint transversals, so $b=0$ gives
$0\leq H_{aa}<\Sigma_{jj}$, i.e., $d_j>0$ for all $j$.

If $H$ were positive semidefinite, its repeated Gram vectors would give
a global fit.  Delete one member of class $a$ and choose two disjoint
transversals among the remaining positions (possible since
$k-1\geq 2$).  Each intact class has $k-2=d+1$ exterior members, so at
least one has its predicted diagonal by \eqref{eq:exception}.  These
rows exhibit $H[-a]$ as a Gram matrix.  A nonzero null vector of $H[-a]$
would give a zero linear combination of those Gram vectors; pairing it
with a surviving copy of $a$ would extend it by zero at $a$ to a nonzero
null vector of $H$.  Thus every $H[-a]$ is positive definite, and Cauchy
interlacing gives $H$ inertia $(s-1,1)$.  This proves~{\rm(a)}.

\stp{Exact diagonal criterion}
Suppose $\Sigma$ has this repeated-label pattern with $H$ of inertia
$(s-1,1)$ and every $H[-a]$ positive definite.  Every disjoint block
factors through $H$, and two disjoint transversals attain rank $s$.  As
in Section~\ref{sec:sharp}, $k-2$ exterior copies per label versus at
most $m-s=k-3$ exceptional diagonals force a principal copy of $H$ in
any putative completion of rank at most $m$.  Hence $\Sigma$ is always
outside $\F_{T(m),m}$.

Put $q_a=H[a,-a]H[-a]^{-1}H[-a,a]$.  Because $H$ has inertia $(s-1,1)$
and $H[-a]$ is positive definite, the Schur complement identity gives
$\delta_a=q_a-H_{aa}=-1/(H^{-1})_{aa}>0$.  If every deletion fits,
the preceding paragraph already gives $d_j>0$.  Delete $i\in I_a$ and
pick intact representatives with Gram matrix $H[-a]$ as above.  Every
survivor $j\in I_a\setminus\{i\}$ has the same orthogonal projection
onto their $(s-1)$-dimensional span, of squared norm $q_a$.  The $k-1$
residual vectors lie in at most $m-(s-1)=k-2$ dimensions and have mutual
inner products $H_{aa}-q_a=-\delta_a$.  Their Gram matrix has the form
\[
  \diag(t_j)-\delta_a\one\one\T,\qquad
  t_j=\|\text{residual}_j\|^2+\delta_a=\Sigma_{jj}-H_{aa}-(\text{noise}_j)<d_j.
\]
Strict positive noise is precisely $t_j<d_j$.  Dividing on both sides by
$\diag(t_j^{1/2})$ produces $I_{k-1}-\delta_a v v\T$ with
$\|v\|^2=\sum_{j\in I_a\setminus\{i\}} 1/t_j$.  Positive semidefiniteness
and rank at most $k-2$ force $\delta_a\sum_j 1/t_j=1$, so
\eqref{eq:slack} is necessary.

Conversely, suppose $d_j>0$ and let $\lambda\in(0,1)$ denote the left
side of \eqref{eq:slack}.  Set $t_j=\lambda d_j\in(0,d_j)$.  Then
$\delta_a\sum_j 1/t_j=1$, so $\diag(t_j)-\delta_a\one\one\T$ is positive
semidefinite of rank $k-2$.  Repeating Gram vectors of $H[-a]$ on the
intact classes and adding orthogonal residual vectors realizing this
Gram matrix on the $k-1$ survivors of $I_a$ uses $(s-1)+(k-2)=m$
dimensions and leaves strictly positive noise $d_j>0$ on intact classes
and $(1-\lambda)d_j>0$ on survivors.  Thus every deletion belongs to
$\F_{T(m)-1,m}$, proving~{\rm(b)}.
\end{proof}

For the nine-variable example of Section~\ref{sec:nine},
$H=8I_3-3J_3$ has $q_a=9$ and $\delta_a=4$.  With a common diagonal $v$,
condition~\eqref{eq:slack} becomes $8/(v-5)<1$, i.e., $v>13$.  At $v=13$
the matrix is still positive definite (least eigenvalue $v-8=5$), yet
strict positive noise fails on the eight-variable deletions; at $v=14$
the integer loadings of Section~\ref{sec:nine} already give strict noise
$9$ and $1$.

\section{One positive direction}\label{sec:signed}

For strictly positive off-diagonal data, use the form on $\R^m$
\[
    [v,w]=v_0w_0-\sum_{i=1}^{m-1}v_iw_i .
\]
We seek vectors with the prescribed mutual pairings and with
$[v_i,v_i]\geq 0$ for every $i$.  By the spectral theorem this asks
for a symmetric completion with nonnegative diagonal, at most one
positive eigenvalue and at most $m-1$ negative eigenvalues.

\begin{theorem}\label{th:signed}
For $m\geq 2$, the least principal test size in this problem is again
$T(m)$.  The same answer holds if all squared norms are required to be
strictly positive.
\end{theorem}

\begin{proof}
Theorem~\ref{th:completion} gives both upper bounds.  Take $s,k$ as in
Section~\ref{sec:sharp}.  Let $w=(1,\ldots,1,1-s)\T\in\R^s$ and let
$P$ be the Euclidean orthogonal projection onto the orthogonal
complement of $\spanof\{\one,w\}$.  Put
\begin{equation}\label{eq:projector}
  H=2J_s-P+\varepsilon I_s,\qquad \varepsilon=\frac1{4ks(s-1)}.
\end{equation}
All entries are strictly positive since $|P_{ab}|\leq 1$, and all
diagonal entries exceed one.  The eigenvalues on the lines of $\one$
and $w$ are $2s+\varepsilon$ and $\varepsilon$, respectively.
The remaining $s-2$ eigenvalues are $-1+\varepsilon$.
Since $\|w\|^2=s(s-1)$, for each label $a$ we have
\[
 (H^{-1})_{aa}
   =\frac{1}{s(2s+\varepsilon)}
      +\frac{w_a^2}{\varepsilon s(s-1)}
      -\frac{P_{aa}}{1-\varepsilon}>4k-2.
\]
The cofactor identity gives $\det H[-a]\ne 0$, and the scalar Schur
complement $\delta_a=1/(H^{-1})_{aa}$ satisfies
$0<\delta_a<1/(2k)$.  Hence $H[-a]$ has inertia $(1,s-2)$.

Repeat each label $k$ times.  The two-transversal argument of
Section~\ref{sec:sharp} forces a principal copy of $H$ in every
completion of rank at most $m$.  This gives two positive directions.

After deleting one copy of $a$, realize $H[-a]$ in signature $(1,s-2)$.
The unique vector in that span with the prescribed pairings has
squared norm $q=H_{aa}-\delta_a$.  In $k-2$ new negative directions
place the simplex of \eqref{eq:simplex} with $\delta=\delta_a$,
using its Euclidean coordinates as the additional components of the
surviving copies of $a$.  The negative sign adds $\delta_a$ to their
mutual pairings, as required.  Each new squared norm is
\[
       q-(k-2)\delta_a=H_{aa}-(k-1)\delta_a>0 .
\]
The total dimension is $m$.  This proves both lower bounds.
\end{proof}

\section{The complex algebraic closure}\label{sec:complex}

Let $B$ be a symmetric complex $n\times n$ array with zero diagonal
(viewing the diagonal zeros as placeholders).  Call an index $i\in[n]$
\emph{active} if row $b_i$ of $B$ is nonzero, and for each active $i$
define the two-dimensional subspace
\[
 U_i=\spanof\{b_i,e_i\}\subset\C^n,
\]
where $e_i$ is the $i$th coordinate row.  Let $r(B)$ be the least
dimension of a subspace of $\C^n$ meeting every active $U_i$
nontrivially (zero rows impose no condition).  For any symmetric
off-diagonal array $D$, let $\mu(D)$ be the minimum rank of an exact
complex symmetric completion of $D$, with $\mu(\varnothing)=0$.

\begin{lemma}\label{lem:projection}
The least $m$ with $B\in V_{n,m}$ equals
\[
 r(B)=\min_{J\subseteq[n]}\bigl(|J|+\mu(B[J^c])\bigr).
\]
\end{lemma}

\begin{proof}
By \cite[Corollary 4.20]{MS}, the complex Euclidean and Zariski closures
of the off-diagonal projection agree.  Suppose $B\in V_{n,m}$, and take
a sequence of complex symmetric matrices of rank at most $m$ whose
off-diagonal entries converge to $B$.  Pass to a subsequence on which
all diagonal entries converge on the Riemann sphere.  Leave rows with a
finite diagonal limit unchanged, and divide every other row by its own
diagonal entry, eventually nonzero.  At each active index $i$ the limit
row is $b_i+\lambda_i e_i$ or $e_i$, hence nonzero in $U_i$.  Since row
scaling preserves rank and the rank bound is closed, the limit rows span
a subspace of dimension at most $m$.  Thus $r(B)\leq m$.

Conversely, let $T\subset\C^n$ meet every active $U_i$ nontrivially and
have dimension $r(B)$.  Set $J=\{i\in[n]:e_i\in T\}$.  At each active
$i\notin J$ a nonzero vector in $T\cap U_i$ scales to $b_i+\lambda_i e_i$;
at each inactive $i\notin J$ take the zero row.  Projecting these rows
to $J^c$ gives a complex symmetric completion $M$ of $B[J^c]$ whose row
space lies in the image of $T$.  The kernel of the projection on $T$
contains the $|J|$ coordinate vectors of $J$, so
$\mu(B[J^c])\leq\rank M\leq r(B)-|J|$.

Finally, given $J\subseteq[n]$ and a symmetric completion $M$ of
$B[J^c]$, set $X=B[J,J^c]$ and $A_t=tI_{|J|}+B[J]$.  For all
sufficiently large real $t$, $A_t$ is invertible and the matrix
\[
 \begin{pmatrix} A_t & X \\ X\T & M+X\T A_t^{-1}X \end{pmatrix}
\]
is symmetric of rank $|J|+\rank M$ by the Schur complement (omitting
empty blocks).  As $t\to\infty$, $A_t^{-1}\to 0$, so the off-diagonal
entries converge to $B$.  Thus $B\in V_{n,|J|+\rank M}$, proving all
three inequalities.
\end{proof}

Limits are genuinely needed in Lemma~\ref{lem:projection}: when
$b_{12}=b_{13}=1$ and $b_{23}=0$, no finite rank-one symmetric
completion exists (since $M_{11}b_{23}=b_{12}b_{13}$ fails), yet the
rank-one matrices $vv\T$ with $v=(t,1/t,1/t)\T$ have $B$ as their
off-diagonal limit, corresponding to $J=\{1\}$.

\begin{lemma}\label{lem:cover}
Let a finite family of nonzero subspaces of dimension at most two in a
finite-dimensional vector space be given.  Call a subspace feasible if
it meets every member of the family nontrivially, and let $r$ be the
least feasible dimension.  For any nonempty list $T_1,\ldots,T_q$ of
feasible subspaces of dimension $r$,
\begin{equation}\label{eq:sum}
 \dim\Bigl(\sum_{j=1}^q T_j\Bigr)
 +\dim\Bigl(\bigcap_{j=1}^q T_j\Bigr)\leq 2r.
\end{equation}
\end{lemma}

\begin{proof}
We induct on $q$, equality holding at $q=1$.  Suppose the sum and
intersection so far are $P$ and $Q$, and let $T$ be the next minimum
feasible subspace.  We claim that $Y=(T\cap P)+Q$ is feasible.  Take any
member $U$ of the family.  If $U\subseteq P$, then $T\cap U$ is a
nonzero subspace of $T\cap P\subseteq Y$.  Otherwise $\dim(U\cap P)\leq 1$
since $\dim U\leq 2$.  Each previous $T_j\subseteq P$ meets $U$
nontrivially, so $U\cap P$ is a line contained in every $T_j$, hence in
$Q\subseteq Y$.

Because $Q\subseteq P$, we have $(T\cap P)\cap Q=T\cap Q$, so
\[\begin{aligned}
 r\leq\dim Y
 &=\dim(T\cap P)+\dim Q-\dim(T\cap Q)\\
 &=r+\dim P-\dim(P+T)+\dim Q-\dim(T\cap Q).
\end{aligned}\]
Thus replacing $(P,Q)$ by $(P+T,Q\cap T)$ cannot increase
$\dim P+\dim Q$, proving~\eqref{eq:sum}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:complex}]
Principal projection preserves membership in $V_{p,m}$ by continuity.
Conversely, let $B$ be a minimal nonmember of order $n$.  By
Lemma~\ref{lem:projection}, $r(B)\geq m+1$.  For each $i\in[n]$,
deleting $i$ gives a member of $V_{n-1,m}$, hence a feasible subspace of
dimension at most $m$ on the remaining coordinates.  Let $T_i\subset\C^n$
be its full inverse image under the coordinate projection dropping $i$.
Then $e_i\in T_i$ and $\dim T_i\leq m+1$.

We check that $T_i$ is feasible for $B$.  If $i$ is active, $e_i\in
T_i\cap U_i$.  For an active $j\ne i$, if row $j$ remains nonzero after
deleting $i$, the projection of $U_j$ is the plane for $j$ in the
deletion, so a nonzero intersection lifts to $T_i\cap U_j$.  If row $j$
becomes zero upon deleting $i$, then $b_j$ is a nonzero multiple of
$e_i\in T_i$.  Hence every $T_i$ is feasible, forcing
$\dim T_i=r(B)=m+1$.  Since $e_i\in T_i$ for all $i$, we have
$\sum_{i=1}^n T_i=\C^n$.  Lemma~\ref{lem:cover} yields
$n\leq 2(m+1)=2m+2$.

For sharpness, take $m+1$ disjoint pairs with off-diagonal entry one on
each pair and zero elsewhere.  The disjoint minor across two
transversals is $I_{m+1}$, which vanishes on the rank-$m$ locus and
therefore on $V_{2m+2,m}$, so the array is outside $V_{2m+2,m}$.
Deleting any index leaves $m$ pairs and an isolated index, which admits
an exact rank-$m$ completion using all-ones blocks on the pairs and zero
on the isolated index.
\end{proof}

One may also verify Lemma~\ref{lem:projection} algebraically without
Euclidean limits: take rows $x_i e_i+y_i b_i$ with
$[x_i:y_i]\in\PP^1$.  Their $(m+1)\times(m+1)$ minors are
multihomogeneous, and projective factors are proper \cite{Stacks}, so
the image of their common zero set is Zariski closed; it coincides with
$\{B:r(B)\leq m\}$ (using $[0:1]$ on inactive rows), contains all exact
rank-$m$ completions, and lies inside $V_{n,m}$ by the block family of
Lemma~\ref{lem:projection}.

\section*{Formal verification and scope}

Four standalone ancillary files in \code{anc/} use Lean~4.37.1 with the
standard library only (\code{import Std}), with no \code{sorry} and no
custom axioms.  In \code{Principal.lean}, \code{Principal.exact\_order}
proves both directions of Theorem~\ref{th:main} for arbitrary $m$ over
any linearly ordered field in which positive elements have square roots;
its predicate tests every principal restriction of exactly the
prescribed order with independent loadings and strict positive noise,
without assuming prior finiteness.  The same module proves both signed
thresholds in Theorem~\ref{th:signed} (\code{Principal.cone\_exact})
using a separate lower family.  In \code{Finiteness.lean},
\code{Finiteness.nine} proves the nine-variable integer example of
Section~\ref{sec:nine} directly.

Two shorter modules verify the core combinatorial steps of the
strengthenings: \code{PrincipalSpan.lean}
(\code{PrincipalSpan.Geometry.critical\_bound}) proves Lemma~\ref{lem:cover}
and the $2m+2$ bound of Theorem~\ref{th:complex} from explicit
subspace-lattice and deletion-lift hypotheses (without formalizing
complex limits, Zariski closure, or the Nullstellensatz), and
\code{DiagonalSupport.lean} (\code{DiagonalSupport.permutation\_support})
proves the private-coordinate and permutation-support step of the $d=0$
case of Theorem~\ref{th:rigid} from the scalar equations~\eqref{eq:force}.
The general inertia formulation in Theorem~\ref{th:completion}, the full
rigidity and diagonal-slack proofs in Theorem~\ref{th:rigid}, the
projector~\eqref{eq:projector} in Theorem~\ref{th:signed}, and the
complex closure equivalence in Lemma~\ref{lem:projection} are given as
written proofs.

\section*{Use of artificial intelligence}

OpenAI Codex was used extensively to develop the mathematical arguments
and examples, search the literature, draft and revise the manuscript,
write the Lean formalizations, and run computational checks.

\end{document}